\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor,etoolbox}
\usepackage[colorlinks=true,allcolors=blue!45!black]{hyperref}
\hypersetup{pdftitle={Large Irreducible Factors and Local Degree Divisibility for Bernoulli Polynomials},pdfauthor={Christopher D. Long},pdfkeywords={Bernoulli polynomials, irreducibility, Newton polygons, large sieve}}
\allowdisplaybreaks
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\makeatletter
\patchcmd{\@maketitle}{\null}{\relax}{}{}
\patchcmd{\@maketitle}{\vskip 2em}{\vskip 0pt}{}{}
\patchcmd{\@maketitle}{\vskip 1.5em}{\vskip .6em}{}{}
\patchcmd{\@maketitle}{\vskip 1em}{\vskip .35em}{}{}
\makeatother
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}

\newcommand{\fr}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\e}{\mathrm e}

\title{Large Irreducible Factors and Local Degree Divisibility for Bernoulli Polynomials}
\author{Christopher D. Long}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $R(n)$ be $n$ minus the largest degree of an irreducible factor of the Bernoulli polynomial $B_n$ over the rationals. We prove $R(n)\ll n^{99/100}(\log n)^2$ for every $n\ge2$. For each $\varepsilon>0$, all but $O_\varepsilon(Y/(\log Y)^\varepsilon)$ integers in $[Y,2Y]$ satisfy $R(n)\ll_\varepsilon\sqrt n(\log n)^{1+\varepsilon}$. For even $n$, every rational factor degree is divisible by $2^{v_2(n)}3^{v_3(n)}$. Consequently, for each fixed positive integer $m$, the polynomial $B_n$ is irreducible for all sufficiently large even $n=m2^a3^b$ with $a,b\ge0$.
\end{abstract}
\noindent{\small\textit{2020 Mathematics Subject Classification.} 11B68, 11R09, 11N36.}\par
\noindent{\small\textit{Keywords.} Bernoulli polynomials, irreducibility, Newton polygons, large sieve.}\par\medskip
\section{Results and the local degree bound}
Define $B_n(X)$ and $B_n=B_n(0)$ by
\[
 \frac{t e^{Xt}}{e^t-1}=\sum_{n\ge0}B_n(X)\frac{t^n}{n!}.
\]
For $n\ge1$ let $L(n)$ denote the largest degree of an irreducible factor
of $B_n(X)$ over $\Q$, and set $R(n)=n-L(n)$. Write $v_p(p)=1$.

\begin{thm}\label{main}
There is an absolute constant $K>0$ such that
\[
 R(n)\le K n^{99/100}(\log n)^2\qquad(n\ge2).
\]
For any fixed $\varepsilon>0$ and all but $O_\varepsilon(Y/(\log Y)^\varepsilon)$
integers $n\in[Y,2Y]$ one has
\[
 R(n)\ll_\varepsilon \sqrt n\,(\log n)^{1+\varepsilon}.
\]
When $n$ is even, each rational factor degree is divisible by
$D(n)=2^{v_2(n)}3^{v_3(n)}$.
\end{thm}

\begin{cor}\label{tower}
For even $n$ with $D(n)>K n^{99/100}(\log n)^2$, the polynomial $B_n(X)$
is irreducible over $\Q$. In particular, for each fixed positive integer $m$,
this holds for all sufficiently large even $n=m2^a3^b$ with $a,b\ge0$.
\end{cor}
\begin{proof}
The cofactor degree $R(n)$ must be divisible by $D(n)$, so the inequality
forces $R(n)=0$. In the indicated family $D(n)\ge n/m$.
\end{proof}

The proof uses two different ways of choosing a prime $p$ near $\sqrt n$
for which $n$ lies just above a multiple of $p-1$. A two-digit case
of Kimura's estimate then bounds the remaining degree. For the local
divisibility at three, the decisive point is the valuation of a sum of
three cubes at each residue root, including repeated roots.

We use the Newton polygon theorem in its standard form \cite{jorza}. An edge of slope
$\lambda$ and horizontal length $h$ gives $h$ roots of valuation $-\lambda$,
counting multiplicity. Over an unramified extension of $\Q_p$, a root of
valuation with reduced denominator $d$ generates an extension of degree
divisible by $d$, by the ramification index formula. In particular, an edge
of vertical change one accounts for a single irreducible factor.

\begin{lem}[Two-digit case of the Kimura bound]\label{local}
Let $p$ be an odd prime and $n=q(p-1)+c$ with $0\le c<q<p$. Then
$R(n)\le pc$.
\end{lem}
\begin{proof}
This specializes Kimura's partial degree bound \cite{kim}. For background
on the earlier Eisenstein criterion of McCarthy \cite{mc} see \cite[p.~330]{adel}.
The two digits of $n$ are given by
$n=(q-1)p+(p-q+c)$. Among positive indices $j\le n$ divisible by $p-1$
with $p\nmid\binom nj$, the least is
\[
 k=(q-c)(p-1)=(q-c-1)p+(p-q+c)=n-pc.
\]
Indeed, by Lucas's theorem (or by comparing coefficients in
$(1+X)^n\equiv(1+X^p)^{q-1}(1+X)^{p-q+c}\pmod p$), each digit of $j$ is bounded by the corresponding
digit of $n$. The digit sum of $j$ must be a positive multiple of $p-1$,
and minimizing $j$ requires filling the units place first.

By von Staudt--Clausen \cite{dlmf} and $B_1=-1/2$, the coefficient $\binom nj B_j$ of
$X^{n-j}$ has valuation at least $-1$, with equality precisely at the
indices just described. Hence the edge ending at $(n,0)$ starts at
$(n-k,-1)$. Its $k$ roots form a single irreducible factor over $\Q_p$.
A rational irreducible factor containing any one of them has degree at least
$k$.
\end{proof}

\section{A prime with a small remainder}
Write $\psi(x)=x-\lfloor x\rfloor-1/2$, $\e(t)=\exp(2\pi i t)$, and let
$\Lambda$ denote the von Mangoldt function. All sums indexed by $p$ run
over primes.

\begin{lem}\label{psi}
For positive integers $M,u$ with $M^2/8\le u\le M^2$ and $M$ large,
\[
 \sum_{M<p\le 2M}(\log p)\,\psi\!\left(\frac{u-1}{p-1}\right)
 \ll M^{49/50}(\log M)^2 .
\]
\end{lem}
\begin{proof}
We adapt the optimization in \cite[Lemma 4.7]{blms} to the present window.
Apply \cite[Lemma 4.4]{blms} with $\kappa=1$ and the shift
$g(p)=(u-p)/(p(p-1))$. Then $u/p+g(p)=(u-1)/(p-1)$.
For each integer $H\ge2$ the absolute value is bounded up to an absolute
factor by
\begin{align*}
 &\sum_{h\le H}\frac{1+uh/M^2}{h}
 \max_{M<T\le2M}\left|\sum_{M<j\le T}\Lambda(j)\e(hu/j)\right|\\
 &\hspace{3em}+\frac{M}{H}+\frac{uH}{M^{3/2}}+\sqrt M\log H.
\end{align*}
By \cite[Lemma 4.5]{blms}, the maximum is
$\ll ((hu)^2 M^{19})^{1/24}(\log(16M))^{11/4}$.
The required condition $M\le(hu)^{3/5}/5$ holds uniformly for $h\ge1$
when $M$ is sufficiently large. The bound becomes
\[
 \ll M^{23/24} H^{13/12}(\log M)^{11/4}+M/H+\sqrt M\,H.
\]
Take $H=\lfloor M^{1/50}/(\log M)^2\rfloor$. The first term has power
$23/24+13/600=49/50$ of $M$ and power $11/4-13/6=7/12$ of $\log M$.
The other terms satisfy the claimed estimate as well.
\end{proof}

\begin{proof}[Proof of the uniform estimate in Theorem~\ref{main}]
Set $M=\lceil 2\sqrt n\rceil$, $E=M^{49/50}(\log M)^2$ and
$C=\lceil A E\rceil$ for an absolute constant $A>0$ to be chosen.
For large $n$, we have $C=o(M)$ and Lemma~\ref{psi} applies at both
$u=n+1$ and $u=n-C+1$. Subtraction gives
\begin{align*}
 &\sum_{M<p\le2M}(\log p)
 \left(\fr{\frac{n}{p-1}}-\fr{\frac{n-C}{p-1}}\right)\\
 &\qquad=C\sum_{M<p\le2M}\frac{\log p}{p-1}+O(E)
  =(\log 2+o(1))C+O(E).
\end{align*}
The last equality uses the prime number theorem and partial summation.
The implied error constant is independent of $A$. Choosing $A$ sufficiently
large gives a positive sum. For some prime in the interval,
$n=q(p-1)+c$ with $0\le c<C$. Here $q=\lfloor n/(p-1)\rfloor\asymp M$
and $q<p$, so $c<q$ eventually. Lemma~\ref{local} gives
$R(n)\le pc\ll M^{99/50}(\log M)^2$. Increasing $K$ absorbs the finitely
many smaller degrees.
\end{proof}

\section{A density-one refinement}
Let $Y$ be large, $M=\lceil2\sqrt Y\rceil$ and
$C=\lceil(\log Y)^{1+\varepsilon}\rceil$. For $n\in[Y,2Y]$ count
\[
 A(n)=\sum_{M<p\le2M}{\bf1}_{\{n\bmod(p-1)<C\}},
 \qquad \mu=C\sum_{M<p\le2M}\frac1{p-1}\gg\frac C{\log M}.
\]
Remainders are least nonnegative residues. By finite Fourier inversion
modulo $p-1$ and collection of equal frequencies,
\[
 A(n)-\mu=\sum_{2\le d\le2M}
 \ \sum_{\substack{1\le a<d\\(a,d)=1}}
 w_d\,T_d(a)\,\e(an/d),
\quad
 w_d=\sum_{\substack{M<p\le2M\\ d\mid p-1}}\frac1{p-1},
\quad T_d(a)=\sum_{j=0}^{C-1}\e(-aj/d).
\]
If $r$ is the remainder of $C$ modulo $d$ then the complete
periods cancel for $a\ne0\bmod d$. Parseval's identity gives
\[
 \sum_{a=1}^{d-1}|T_d(a)|^2=dr-r^2\le Cd.
\]
Thus the sum of squared moduli of the Fourier coefficients is bounded by $CW$, where
\[
 W=\sum_{d\le2M}d w_d^2.
\]
Distinct reduced frequencies are separated modulo one by at least $(4M^2)^{-1}$.
By the dual additive large sieve \cite[Lemma 17.4 and Theorem 17.5]{ked},
\[
 \sum_{Y\le n\le2Y}|A(n)-\mu|^2\ll (Y+4M^2)CW\ll YCW .
\]
We show $W\ll1/\log M$ below. It follows that $\ll Y\log M/C$
integers have $A(n)=0$. For all others, a prime counted by $A(n)$
gives $n=q(p-1)+c$ with $q\asymp M$, $q<p$ and $c<C<q$.
Lemma~\ref{local} yields $R(n)\le2MC$, proving the density assertion.

\paragraph{Uniform sieve estimates.}
We give the estimates for one and two linear forms explicitly to track
the dependence on their slopes. For a related application of prime-pair
sieving to shifted primes see Fan \cite{fan}.

Write $U(m)=m/\varphi(m)$. For each fixed $s>0$ we have $\sum_{m\le T} U(m)^s\ll_s T$. Expand as a divisor sum over squarefree divisors with local weights $(1-1/p)^{-s}-1=O_s(1/p)$. After averaging, the extra divisor in the denominator gives a convergent Euler product. Hence
\[
\sum_{m\le T}\frac{U(m)^2}{m}\ll\log(2T),\qquad
\sum_{m\ge1}\frac{1}{m\varphi(m)}<\infty.
\]
Consider an interval of length $D$, with $D$ large and $D\le 2M$. Count integers $v$ in the interval for which one or two forms $k_i v+1$ are all primes greater than $M$. Write $h=1$ or $2$ for the number of forms and take distinct positive integers $k_i$. Set $B=2k_1$ for one form and $B=2k_1 k_2|k_1-k_2|$ for two. The count is
\[
\ll \frac{D\,U(B)^h}{(\log D)^h}.
\]
Indeed, for each prime $p\le Q=\lfloor\sqrt D\rfloor$ coprime to $B$, exactly $h$ distinct classes are forbidden, since the primes being counted exceed $Q$. Apply the large sieve for sifted sets \cite[Theorem 18.4]{ked} to the indicator of the survivors. Cancel the survivor count when positive. The numerator is $O(D+Q^2)$ and the denominator is at least
\[
\sum_{\substack{q\le Q\\(q,B)=1}}\frac{\mu_{\rm Mob}(q)^2 h^{\omega(q)}}{q}
\gg \frac{(\log Q)^h}{U(B)^h},
\]
where $\mu_{\rm Mob}$ is the M\"obius function and $\omega(q)$ counts distinct prime divisors. Indeed each eligible prime contributes $h/(p-h)\ge h/p$ in the sieve denominator. For the last inequality, restoring omitted primes increases the sum by at most $\prod_{p\mid B}(1+h/p)\le U(B)^h$. For $h=1$ the unrestricted sum is bounded below by the harmonic weight of odd squarefree integers up to $Q$, which is $\gg\log Q$ by excluding odd prime squares. For $h=2$ the unrestricted sum counts ordered coprime squarefree pairs with product at most $Q$ weighted by the reciprocal of that product. Start with odd pairs $u,v\le\sqrt Q$. Removing odd prime squares in either coordinate or a common prime removes at most a fraction $3\sum_{m\ge3,\ m\ {\rm odd}}m^{-2}=3(\pi^2/8-1)<1$ of the harmonic weight. Here odd multiples of an odd $m$ have at most $1/m$ of the odd harmonic weight. This proves both estimates uniformly in the slopes.

\paragraph{Summing the weights.}

For $d\le\sqrt M$, the one-form estimate with slope $d$ and interval length $M/d$ gives $w_d\ll 1/(\varphi(d)\log M)$. Summing $d w_d^2$ over these $d$ costs $O(1/\log M)$ by the moment bound above.

For $d>\sqrt M$ expand $w_d^2$. On the diagonal write $p-1=kd$ with $k\le2\sqrt M$. Since $d/(p-1)^2\le 1/(kM)$, the one-form estimate for $kd+1$ bounds the diagonal sum by
\[
\ll\frac1{\log M}\sum_{k\le2\sqrt M}\frac1{k\varphi(k)}\ll\frac1{\log M}.
\]
For distinct primes take dyadic intervals $D<d\le2D$ beginning at $D=\sqrt M$ and set $K=2M/D$. Write their predecessors as $kd,ld$ with $k\ne l$ and $k,l\le K$. By the two-form estimate and the bound $d/((kd)(ld))\le 2D/M^2$ for pairs in the window, the contribution of this interval is
\[
\ll\frac{D^2}{M^2\log^2 D}\sum_{\substack{k,l\le K\\k\ne l}}U(2kl|k-l|)^2.
\]
Use $U(2kl|k-l|)\le 2U(k)U(l)U(|k-l|)$. H\"older with exponents $3,3,3$ and the sixth-moment bound give $O(K^2)$ for the sum, since each positive difference has at most $2K$ representations. Thus each interval costs $O(1/\log^2 M)$. There are $O(\log M)$ intervals. This proves the asserted bound for $W$.

\section{Divisibility at two and three}
Write $F_{p,n}(X)=pB_n(X)$, which is $p$-integral by von Staudt--Clausen.
The polynomial power-sum identity gives
\begin{equation}\label{power}
 \sum_{u=0}^{p-1}(X+u)^n
 =F_{p,n}(X)+\sum_{j=2}^{n+1}
 \frac{p^j}{j}\binom n{j-1} B_{n+1-j}(X).
\end{equation}
Indeed, sum the differences of $B_{n+1}(X+u)/(n+1)$ and use the Appell
translation formula. With $a=v_p(n)$, each term of the last sum has
coefficient valuations at least
\[
 j-1+a-v_p(j)-v_p(j-1),
\]
using $\binom n{j-1}=\frac n{j-1}\binom{n-1}{j-2}$.
For odd $p$ this is at least $a+1$ for $j\ge2$. For $p=2$ it is at least
$a+1$ for $j\ge3$. These inequalities follow from the coprimality of
$j$ and $j-1$ and the bound $v_p(j(j-1))\le\lfloor\log_p j\rfloor$.

Suppose $p\mid n$ and the reduction $\overline F_{p,n}$ is nonzero of
degree $d$. If $d<n$ the edge from $(d,0)$ to $(n,1)$ gives one block
of $n-d$ nonintegral roots. For each root $\alpha$ of the reduction
of multiplicity $h$, take a lift $t$ in a finite unramified extension
with residue field containing all reduction roots. The first unit
coefficient of $F_{p,n}(t+X)$ is at $X^h$. If $v_p(F_{p,n}(t))=1$,
the edge from $(0,1)$ to $(h,0)$ shows that all $h$ roots reducing to
$\alpha$ form one irreducible block over that extension. This argument
applies separately to each residue. These blocks, when all the tests
succeed, exhaust the degree. Over the unramified field a rational factor
must contain each irreducible block in full or omit it.

\begin{prop}\label{two}
For even $n$, every rational factor degree of $B_n(X)$ is divisible by
$2^{v_2(n)}$.
\end{prop}
\begin{proof}
This divisibility follows from the dyadic block analysis of Zhanakhmetov
\cite[Sections 2--3]{zhan}, with the nonintegral edge as in
Patel--Siksek \cite[Lemma 4.1]{ps}. We give a direct proof. Write $n=2^a m$ with
$m$ odd, $a\ge1$, and $F=F_{2,n}$. By \eqref{power},
\[
 F(X)\equiv X^n+(X+1)^n-2n B_{n-1}(X)\pmod 4.
\]
Consequently $\overline F=(X^m+(X+1)^m)^{2^a}$.
The inner polynomial has degree $m-1$ with simple roots
$\alpha=1/(\eta-1)$ for $\eta^m=1$, $\eta\ne1$. Neither $0$ nor $1$
is a root. The nonintegral block has size $2^a$.

For a lift $t$ as above, $((t+1)/t)^m\equiv1\pmod2$, so
$((t+1)/t)^n\equiv1\pmod4$. If $a\ge2$ we get
$F(t)\equiv 2t^n\pmod4$, giving a block of size $2^a$ in each residue.

If $a=1$, the odd-index expansion and von Staudt--Clausen give
\[
 2B_{n-1}(X)\equiv X^{n-1}+X^{n-2}+X(X+1)^{n-2}\pmod 2.
\]
Indeed, the even-index binomial terms including the index zero sum to
$X(X+1)^{n-2}$ modulo two, the index zero term must be removed, and
the index one term contributes $X^{n-2}$. Thus
\[
 F(t)/2\bmod 2
 =\alpha^n+\alpha^{n-1}+\alpha^{n-2}
   +\alpha(\alpha+1)^{n-2}
 =\alpha^{n-2}\frac{\alpha^4+\alpha+1}{(\alpha+1)^2},
\]
where $(\alpha+1)^n=\alpha^n$. Only the zeros of $X^4+X+1$ can fail
the valuation-one test. This quartic has no root in $\F_2$ and is not
divisible by $X^2+X+1$, so is irreducible. A root of $B_n$ in one of the
exceptional classes therefore generates an extension of $\Q_2$ with
residue degree divisible by four. Every other integral class gives
a block of size two. In every case the required divisibility follows.
\end{proof}

\begin{prop}\label{three}
For even $n$, every rational factor degree of $B_n(X)$ is divisible by
$3^{v_3(n)}$.
\end{prop}
\begin{proof}
Assume $n=3^a m$ with $a\ge1$ and $3\nmid m$. Then $m$ is even. By
\eqref{power}, $F=F_{3,n}$ reduces to
\[
 \overline F=\bigl(X^m+(X+1)^m+(X+2)^m\bigr)^{3^a}.
\]
The inner polynomial takes the value $2$ everywhere on $\F_3$. Thus
the reduction is nonzero and its degree and every root multiplicity
are divisible by $3^a$. This also handles the nonintegral block.

For any reduction root $\alpha$ and its lift $t$, put
$A_i=(t+i)^{n/3}$ for $i=0,1,2$. Each $A_i$ is a unit, and
$S=A_0+A_1+A_2\equiv0\pmod3$ because $S^3\equiv F(t)\pmod3$.
Now \eqref{power} yields
\[
 F(t)\equiv \sum_{i=0}^2 A_i^3
 = S^3-3S\sum_{i<j}A_i A_j+3A_0A_1A_2
 \equiv 3A_0A_1A_2\pmod9.
\]
This proves the valuation-one condition in every class. Each block has
size divisible by $3^a$.
\end{proof}

The two propositions complete Theorem~\ref{main}, since their divisors
are coprime.

\section{A limitation at five}
The local degree argument cannot impose the full $p$-part of the degree
at every prime divisor $p$ of $n$. This limitation occurs even when
$p-1$ divides $n$.

\begin{prop}
The polynomial $B_{940}$ has an irreducible factor of degree four
over $\Q_5$.
\end{prop}
\begin{proof}
Let $t^4=2$. Modulo five, every root of $X^4-2$ has order $16$ because
$2$ has order four. Since $5$ has order four modulo $16$, the reduction
is irreducible. Thus $\Q_5(t)$ is unramified of degree four.

Set $F=5B_{940}$. The following rows list coefficient vectors in the basis
$1,t,t^2,t^3$. Each entry for index $r$ in a vector for $(t+u)^k$ is
$\sum_{i\equiv r\bmod4}\binom ki u^{k-i}2^{(i-r)/4}$, with $0\le i\le k$.
\[
\begin{array}{c@{\qquad}cc}
\toprule
 u &(t+u)^{940}\bmod25 &(t+u)^{939}\bmod5\\
\midrule
0&(18,0,0,0)&(0,0,0,4)\\
1&(8,24,21,4)&(1,3,3,1)\\
2&(8,7,4,3)&(3,2,1,1)\\
3&(8,18,4,22)&(2,2,4,1)\\
4&(8,1,21,21)&(4,3,2,1)\\
\bottomrule
\end{array}
\]
By \eqref{power}, summing gives $F(t)\equiv0\pmod{25}$ and
$5B_{939}(t)\equiv3t^3\pmod5$. Hence $v_5(F'(t))=1$.
Since $\overline F$ is a fifth power, the quadratic coefficient of
$F(t+X)$ is divisible by five. It follows that $F(t+5X)/25$ is integral
and reduces to a nonconstant linear polynomial. Hensel's lemma gives a
root of $F$ in $\Q_5(t)$ reducing to $\bar t$. Its residue degree is
four, proving the assertion.
\end{proof}
This example concerns a factor over $\Q_5$ only. It has no implication
of reducibility over $\Q$.

\smallskip
\noindent\textit{AI assistance.} ChatGPT assisted with proof development, literature searches, computational checks and writing.

\end{document}